\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{A strict projection-induced charge variance\\in the Rice--Mele pump}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\texttt{teller.lin@outlook.com}\\\href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
\date{26 December 2026 (revised disclosure and references)}
\begin{document}
\maketitle
\begin{abstract}
We compare genuine two-time projective charge measurements with a one-sided ordered generating function in one cycle of the connected, half-filled Rice--Mele chain. At a physical middle cut, taking the thermodynamic limit before the adiabatic limit gives the same integer mean transfer in both protocols. The projective variance strictly exceeds the ordered second cumulant. We identify the exact excess as a sum of squared Hilbert--Schmidt norms built from the initially filled band and a ballistic velocity projection. A nonzero final-cut contribution survives even though the corresponding commutator tends strongly to zero. We also derive a division-free Fredholm determinant formula for the full projective law. The finite open-chain probabilities converge in every fixed exponentially weighted total variation norm, in the same order of limits and along a particular simultaneous path of linear chain length.
\end{abstract}

\section{Introduction}
Quantized mean transport in a filled-band adiabatic pump does not characterize its charge fluctuations \cite{Thouless}. A second distinction is operational: the first of two projective half-charge measurements dephases the initial charge sectors; an ordered product of two charge exponentials does not perform that measurement \cite{SR}. We keep the chain connected at both measurements. The new calculation is the pointwise strict coefficient of the excess noise in this specific protocol, not the general distinction between charge counting prescriptions. The proof starts from the actual finite open chain, retains the order of limits, and separates the trace pairing for the mean from the Hilbert--Schmidt limit for the fluctuations.

Related work on optimal scattering pumps establishes noiseless integral charge
transfer under reservoir/scattering hypotheses \cite{AEGS}; that setting does not
identify the bare half-chain projective law here. The explicit dispersive open
dimer protocol in \cite{Tao263} gives a nondegenerate finite-support limiting
two-projective law with integer mean using a split-cell initial cut, a hold and
local swap sequence. The present connected smooth Rice--Mele cycle has a
whole-cell cut, no such hold/swap construction, and derives its strict excess
over the ordered cumulant and its own static Fredholm law.

\section{Model and result}\label{model-and-result}

Use cells \(x=-L,\ldots,L-1\), each ordered \(A,B\), open at the two
ends, with \(2L\) spinless particles in the initial ground state. In
units \(\hbar=1\), set \[
 a=J+\delta_0\cos(2\pi s),\qquad b=J-\delta_0\cos(2\pi s),\qquad
 d=-m_0\sin(2\pi s),\qquad s=t/T.
\] The diagonal is \((d,-d)\), the intracell hopping is \(a\), and the
\(B_x,A_{x+1}\) hopping is \(b\), with real adjoints. Fix
\(0<\delta_0<J\) and \(m_0>0\). The observable counts particles on
\(Q=1_{x\ge0}\), with transfer equal to final minus initial. Every limit
below takes \(L\to\infty\) at fixed \(T\) before \(T\to\infty\).

Write \(P\) for the initially filled one-particle projection, \(U\) for
the exact one-cycle propagator, \(A_T=U^*QU\), and \(D_T=A_T-Q\). On the
line, with Fourier transform \(\sum_x e^{-ikx}\psi_x\), define \[
 h(k,s)=(a+b\cos k)\sigma_x+b\sin k\,\sigma_y+d\sigma_z,\quad
 E=|{\bf h}|,\quad H_0=h(k,0)/E(k,0),\quad P=(1-H_0)/2,
\] \[
 V=\tfrac12(1-\operatorname{sgn}(\sin k)H_0),\qquad
 C=QP(1-Q),\quad v=\|C\|_2^2,\quad Z=[V,C].
\] The norms with subscripts 1 and 2 are trace and Hilbert--Schmidt
norms. The result is \[
 \boxed{\begin{aligned}
 \mu_{\rm TPM}=\mu_{\rm ord}&=-1,\\
 \kappa_{2,\rm ord}&=2v,\\
 \operatorname{Var}_{\rm TPM}(m-n)&=2v+\|Z\|_2^2+\tfrac12\|Z-Z^*\|_2^2,\qquad
 0<v<\infty,\quad 0<\|Z\|_2<\infty .
 \end{aligned}}
\] Here \(v\) is the limiting initial variance of the finite right-half
charge. The coherent entry is the cumulant of the specified ordered
function. Its finite-size interpretation need not be probabilistic.

\section{Finite projective and ordered
protocols}\label{finite-projective-and-ordered-protocols}

Use hats for additive second quantization, \(\Pi_n\) for the spectral
projections of \(\widehat Q\), and \(\mathcal U=\Gamma(U)\). For the
initial Slater density matrix \(\rho\), the actual joint probability is
\[
 p(n,m)=\operatorname{Tr}(\Pi_m\mathcal U\Pi_n\rho\Pi_n\mathcal U^*\Pi_m).
\] Summation against \(e^{i\lambda(m-n)}\) gives the expectation of
\(e^{i\lambda\widehat A_T}e^{-i\lambda\widehat Q}\) in
\(\sum_n\Pi_n\rho\Pi_n\). The ordered protocol uses \(\rho\) itself. The
phase integral of \(e^{i\theta\widehat Q}\rho e^{-i\theta\widehat Q}\)
kills exactly the unequal charge blocks. This is the charge-projection
step in \cite[Eq.~(11)]{SR}. Each integrand is Slater with projection \[
 P_\theta=e^{i\theta Q}Pe^{-i\theta Q}=P+\Delta_\theta,\qquad
 \Delta_\theta=(e^{i\theta}-1)C+(e^{-i\theta}-1)C^*.
\] Use \(\mathbb E_\theta\) for normalized uniform integration. The
mixture need not be Slater.

For any such projection \(R\), let \(u_R=\operatorname{tr}RD_T\). The
ordered second raw moment is \[
 u_R^2+\tfrac12\|[D_T,R]\|_2^2+\operatorname{tr}R[Q,A_T].
\] Indeed the second-order product gives
\(\widehat D_T^2+[\widehat Q,\widehat A_T]\). Acting on a Slater vector,
the component of \(\widehat D_T\) perpendicular to it consists of
orthogonal particle-hole excitations with total squared norm
\(\|(1-R)D_TR\|_2^2\). This is half the commutator norm squared. The
ordering term averages to zero exactly since
\(\mathbb E_\theta P_\theta\) commutes with \(Q\). Consequently \[
 \mu_{\rm TPM}(L,T)=\mathbb E_\theta u_{P_\theta},\qquad
 \operatorname{Var}_{\rm TPM}(L,T)=
 \tfrac12\mathbb E_\theta\|[D_T,P_\theta]\|_2^2+
 \operatorname{Var}_\theta u_{P_\theta}.
\] These identities concern derivatives at zero. Neither projective
outcome is a measurement of \(\widehat D_T\), and \(\theta\) is an
integration variable.

\section{Thermodynamic limit at fixed
time}\label{thermodynamic-limit-at-fixed-time}

The finite off-diagonal block \(aI+bS\), with \(S\) a truncated shift,
has determinant \(a^{2L}\). Squaring the Hamiltonian gives energies
paired at \(\pm\sqrt{d^2+\sigma_j^2}\) for the singular values of this
block. Initially \(\sigma_{\min}\ge 2\delta_0\). Halfway through the
loop the vector with entries \((-a/b)^j\), \(0\le j<2L\), annihilates
all but the last row of the upper triangular block, giving
\(\sigma_{\min}\le a(a/b)^{2L-1}\). Thus the finite splitting is
positive and can be exponentially small. Adiabatic return at fixed size
would give zero unprojected transfer. We never apply an adiabatic
theorem uniform in this edge gap.

At fixed \(T\), \(D_T\) is the time integral of the conjugated current
\(i[h,Q]\) supported on the middle bond, of trace norm \(2b\). With
finite differences extended by zero, \[
 \|D_{T,L}-D_T\|_1\longrightarrow0,\qquad \|D_{T,L}\|_1,\|D_T\|_1\le 2(J+\delta_0)T.
\] Indeed each of the two evolved cut vectors in the current converges
in norm uniformly on the time interval. Terms below order \(L-1\) in the
Dyson series agree with the line, and the remaining norm is bounded per
series by \(\sum_{j\ge L-1}((2J+m_0)T)^j/j!\). Apply the rank-one trace
norm identity before integration.

At time zero the negative projection is \((1-h(h^2)^{-1/2})/2\).
Expanding the inverse square root about \(M^2=(2J+m_0)^2\) gives a tail
bounded by a constant times \((1-4\delta_0^2/M^2)^{j+1}\) after order
\(j\). The retained projection polynomial has range at most \(2j+1\).
Hence \(P_L\to P\) strongly by agreement on finitely supported vectors,
and all kernels decay uniformly exponentially in cell separation. Across
the middle cut the bound is \(K e^{-c(x+|y|)}\) for \(x\ge0>y\).
Absolute summation of matrix units gives \(C_L\to C\) in trace norm and
\([Q,P]=C-C^*\) trace class. In particular the initial number variance
tends to \(v\).

These estimates pass every finite moment above to the line. For example
the products of the strongly converging twisted projections with
\(D_{T,L}\) converge in trace norm in either order by finite-rank
approximation. All bounds at fixed \(T\) are uniform in \(\theta\). This
step never separates two infinite half-charge traces.

\section{Adiabatic return and mean
transfer}\label{adiabatic-return-and-mean-transfer}

Let \(P_\nu(k,s)\) be the eigenprojections at energies \(\nu E\) for
\(\nu=\pm1\). The gap bound \(E\ge\min(2\delta_0,m_0)\) follows by
minimizing in \(k\). Let \(\Phi=\int_0^1 E\,ds\). Parallel transport
generated by \([\partial_sP_-,P_-]\) gives the return approximation \[
 U_a=\sum_\nu e^{-iT\nu\Phi}w_\nu P_\nu(k,0),\qquad U=U_a W .
\] The holonomies \(w_\nu\) are smooth periodic unit scalars. The bounds
needed are \[
 \|W-1\|_\infty=O(T^{-1}),\qquad \|\partial_k W\|_\infty=O(1).
\] To see the derivative bound without differentiating a big-O estimate,
use the corresponding evolving frame up to \(s\). Its residual solves
\(\partial_s W=B W\), \(W(0)=1\), where \(B\) is a sum of smooth
off-diagonal amplitudes times \(e^{\pm2iT\int_0^s E}\). The parallel
generator has zero band diagonal. Integration by parts in \(s\) bounds
\(F=\int_0^s B\) by \(O(1/T)\) uniformly, since the phase derivative
divided by \(T\) is bounded away from zero. Differentiating the
integrated expression costs at most one power of \(T\), so \(F_k=O(1)\).
Now \(W-1=FW-\int_0^s F B W\). Also
\(\int_0^s B_k W=F_kW-\int_0^s F_k B W=O(1)\). The differentiated
integral equation and Gronwall give the second bound. This works with
nonzero endpoint driving speed.

For the exact mean use the identity \[
 \operatorname{tr}PD_T=\int \operatorname{tr}_{2}(P U^*i\partial_k U)\,\frac{dk}{2\pi}.
\] In the kernel of \([Q,U]\), summing \(Q_{y+r}-Q_y\) over \(y\) yields
\(r\), which gives this sign for the stated transform. The kernels at
fixed time have summable first moments. For an independent error check
choose smooth periodic initial eigenvectors \(u_\pm\) (available
directly from the initial nonvanishing off-diagonal entry). Write \[
 Uu_-=\alpha e^{iT\Phi}w_-u_-+\beta e^{-iT\Phi}w_+u_+ .
\] Then \(\alpha-1,\beta=O(1/T)\), their derivatives are bounded and
\(|\alpha|^2=1-|\beta|^2\). The integrand is
\(i\langle Uu_-,\partial_k(Uu_-)\rangle-i\langle u_-,\partial_k u_-\rangle\).
Dynamic derivative errors are \(O(T|\beta|^2)\), off-diagonal frame
terms are \(O(|\beta|)\), and the remaining amplitude derivative
integrates to \(O(1/T)\) since \(\int\alpha'=0\) and
\((\bar\alpha-1)\alpha'+\bar\beta\beta'=O(1/T)\). The full lower
dynamical derivative integrates to zero. What survives is
\(i\bar w_-w_-'\) integrated with measure \(dk/(2\pi)\).

With connection \(i\langle u,du\rangle\), the lower curvature in order
\(k,s\) is
\(i\operatorname{tr}_{2}P_-[\partial_kP_-,\partial_sP_-]=\frac12{\bf n}\cdot(\partial_k{\bf n}\times\partial_s{\bf n})\),
\({\bf n}={\bf h}/E\), by the Pauli product rule. In the parallel frame
its integral over \(s\) is the initial minus final connection, hence
\(-i\bar w_-w_-'\). To check degree independently, the \textbf{south}
pole occurs only at \(k=\pi,s=1/4\) on the torus. There
\(\partial_s h_x=-4\pi\delta_0,\ \partial_k h_y=-b\), and the transverse
Jacobian in order \(k,s\) is negative. The outward normal points down,
giving local degree \(+1\). Thus the integrated curvature divided by
\(2\pi\) is \(+1\), and the coherent mean is \(-1+O(T^{-1})\).

\section{Ballistic limit and the final-cut
fluctuation}\label{ballistic-limit-and-the-final-cut-fluctuation}

\textbf{Ballistic projection.} Let \(X\) multiply by the cell
coordinate. For fixed real \(\xi\), \(e^{i\xi X/T}\) shifts momentum
from \(k\) to \(k-\xi/T\). In \(U_a(k)^*U_a(k-\xi/T)\) the unequal-band
products are \(O(|\xi|/T)\) by smooth orthogonality. The equal-band
products tend uniformly to \(e^{i\xi\nu\Phi'}P_\nu(k,0)\). Continuity of
translations in \(L^2\) and the uniform return error therefore give \[
 U^* e^{i\xi X/T} U \ \xrightarrow{\rm strong}\ e^{i\xi \mathcal V},\qquad
 \mathcal V=\sum_\nu \nu\Phi' P_\nu(k,0),\quad
 \Phi'=-\sin k\int_0^1 ab/E\,ds .
\] For each normalized vector these characteristic functions imply weak
convergence of its scalar spectral measures. Since \(ab>0\), only two
momenta have zero speed, so the limiting measure has no atom at zero.
The half-line probabilities converge, including the site \(x=0\).
Polarization gives weak operator convergence of \(A_T\) to
\(1_{[0,\infty)}(\mathcal V)=V\). As both are projections, convergence
of the squared norms on each vector upgrades this to strong operator
convergence. In particular \([V,P]=0\). This derivation does not
postulate an incoherent band mixture.

\textbf{Oscillatory dephasing.} For a fixed smooth band amplitude the
integral with phase \(e^{\pm iT\Phi}\) or \(e^{\pm2iT\Phi}\) goes to
zero. Remove small neighborhoods of the two stationary momenta,
integrate by parts on the complement, then shrink the neighborhoods.
Approximation extends this to \(L^1\) amplitudes. Thus \(U\) tends
weakly to zero, and in fixed integrable tests of conjugated smooth
momentum multipliers the unequal bands dephase. This argument alone
cannot be applied to an arbitrary moving cut kernel or a squared
Hilbert--Schmidt norm.

\textbf{Final-cut norm.} Write \(R_T=UPU^*\). Since \(U_a\) commutes
with \(P\), \[
 R_T-P=U_a(WPW^*-P)U_a^* .
\] Its sup norm is \(O(1/T)\) and its momentum derivative is \(O(1)\)
because \(\partial_k U_a=O(T)\) multiplies a small difference. For any
smooth convolution symbol \(F\), counting the \(|r|\) pairs separated by
displacement \(r\) across the step gives \[
 \|[Q,F]\|_2^2=\sum_r |r|\|F_r\|_{\rm F}^2
 \le \|F\|_{L^2}\|\partial_k F\|_{L^2}
\] with normalized momentum measure and Frobenius norm. Consequently \[
 [A_T,P]=U^*[Q,R_T]U=U^*[Q,P]U+O_{\mathrm S_2}(T^{-1/2}).
\] Conjugation preserves the squared norm \(2v\) of the leading term,
although it tends weakly to zero in \(\mathrm S_2\). Indeed \([Q,P]\)
is compact and \(U\psi\rightharpoonup0\), so \([Q,P]U\psi\to0\) in norm.
Test first against rank-one operators, then use density and bounded
Hilbert--Schmidt norms. Equivalently the strong limit of \(A_T\) implies
strong operator convergence of its commutator to zero. Neither proof
gives Hilbert--Schmidt norm convergence to zero. This is the separate
contribution \(v\) from the final measurement.

\section{Trace-class pairing and mean
cancellation}\label{trace-class-pairing-and-mean-cancellation}

For uniformly bounded strongly converging operators, testing against a
fixed trace-class operator passes to the limit by finite-rank
approximation. Multiplication on the right of a Schatten-class factor in
its ideal norm also needs strong convergence of the adjoints, available
for the self-adjoint \(A_T\). We never test \(V-Q\) against \(P\) to
calculate the transported mean.

At finite \(T\), cyclicity with \(D_T\) trace class gives \[
 \operatorname{tr}P[Q,A_T]=\operatorname{tr}[P,Q]D_T
 \to\operatorname{tr}[P,Q](V-Q)=0.
\] Indeed \([P,Q]\) is trace class and off-diagonal in the \(P\)
splitting for the \(V\) pairing, and in the \(Q\) splitting for the
\(Q\) pairing. In particular \(\operatorname{tr}V(C-C^*)=0\). Put
\(z=\operatorname{tr}VC\). The last identity gives \(z=\bar z\). Site
conjugation \(K\) fixes \(P,Q,C\), whereas \(KVK=1-V\), since
\(\overline{H_0(-k)}=H_0(k)\) and the velocity sign flips. Therefore \[
 \bar z=\operatorname{tr}(1-V)C=-z
\] because \(C\) is off-diagonal across the cut. Hence \(z=0\). This
uses the full trace-class property of \(C\). Merely knowing its squared
norm would not authorize that trace.

It follows uniformly in \(\theta\) that \[
 u_{P_\theta}-u_P=\operatorname{tr}\Delta_\theta D_T
 \longrightarrow \operatorname{tr}\Delta_\theta(V-Q)=0 .
\] Uniformity follows from the two fixed coefficients \(C,C^*\) with
bounded phase multipliers. The phase variance of the means is therefore
zero in the limit. This also checks the sign and disappearance of the
ordered commutator without assuming the two protocols agree at finite
time.

\section{Exact excess and strict
positivity}\label{exact-excess-and-strict-positivity}

Split the commutator as \[
 [D_T,P_\theta]=[A_T,P]+\big([A_T,\Delta_\theta]-[Q,P_\theta]\big).
\] The parentheses converge in Hilbert--Schmidt norm to
\(B_\theta-J_\theta\), where \(B_\theta=[V,P_\theta]\) and
\(J_\theta=[Q,P_\theta]\). This follows by approximating \(C,C^*\) by
finite-rank operators on both sides. The convergence is uniform in
\(\theta\). The first term is weakly null in the same space with
limiting squared norm \(2v\). Its pairing with the parentheses goes to
zero, by the norm convergence and weak convergence against the fixed
limit for each phase. All norms here are bounded uniformly in the phases
and large \(T\). Thus \[
 \lim_{T\to\infty}\tfrac12\|[D_T,P_\theta]\|_2^2
 =v+\tfrac12\|B_\theta-J_\theta\|_2^2 .
\] At zero twist \(B_{\theta=0}=0\), and \(\|J_\theta\|_2^2=2v\) at
every phase by unitary invariance. The ordered cumulant then follows,
since the ordering term vanishes. For the phase average,
\(KB_\theta K=-B_{-\theta}\) and \(KJ_\theta K=J_{-\theta}\). Thus the
real Hilbert--Schmidt cross term is odd and integrates to zero. The
limiting TPM variance is \(2v+\frac12\mathbb E_\theta\|B_\theta\|_2^2\).

Since \([V,C^*]=-Z^*\), the three Fourier coefficients of \(B_\theta\)
at \(1,-1,0\) are \(Z,-Z^*,Z^*-Z\). Orthogonality gives exactly the
excess in Section~2. This rules out cancellation between the two off-diagonal
charge blocks.

\textbf{Strict positivity.} If \(C=0\), translation invariance would
force each positive displacement coefficient of \(P\) to vanish, and
self-adjointness would remove all negative ones. This contradicts the
nonzero \(\sigma_y\) component at \(k=\pi/2\) and its opposite at
\(-\pi/2\), since \(b(0)>0\). Thus \(v>0\).

Choose a site vector \(e\) with \(Ce\ne0\). The estimate in Section~4 gives
\(\|(C\psi)_x\|\le K' e^{-cx}\|\psi\|\) for \(x\ge0\), and zero on the
left. It applies even to \(\psi=Ve\), for which exponential localization
cannot be assumed. If \(Z=0\), write \(f=\mathcal F Ce\),
\(g=\mathcal F CVe\). Both are analytic in a strip, and almost
everywhere \[
 f-2g=\operatorname{sgn}(\sin k)H_0 f .
\] Near zero \(H_0\) is analytic by the gap. The positive interval
forces \(f-2g=H_0f\) across zero by analytic continuation. The negative
interval forces \(f-2g=-H_0f\) on the same neighborhood. Hence
\(H_0f=0\) there. Invertibility and analytic uniqueness give \(f=0\)
everywhere, a contradiction. Therefore \(Z\ne0\), while
\(\|Z\|_2\le2\|C\|_2\) ensures finiteness. This strict inequality is
pointwise in the fixed model parameters. It supplies no uniform positive
constant as the initial intercell hopping tends to zero.

\section{The full one-cycle transfer
laws}\label{the-full-one-cycle-transfer-laws}

Retain the same sequential limit and let
\(p_{L,T}(j)=\sum_{m-n=j}p(n,m)\). At finite size define \[
\begin{aligned}
z&=e^{i\lambda}-1,\qquad z'=e^{-i\lambda}-1,\qquad B_T=e^{i\lambda A_T}e^{-i\lambda Q},\\
d_T(R)&=\det(I+R(B_T-I)).
\end{aligned}
\] The Slater determinant identity gives the ordered function as
\(d_T(P)\), and the genuine projective characteristic function as
\(\mathbb E_\theta d_T(P_\theta)\). Each determinant is of identity plus
trace class. In the thermodynamic step, all finite cut differences are
embedded by zero and the fixed step \(Q\) is extended to the line. We
use \(\mathrm S_1,\mathrm S_2\) for the trace and Hilbert-\/-Schmidt
ideals. The exact projection identity \[
 B_T-I=z D_T e^{-i\lambda Q}
\] now gives trace-norm convergence of \(P_{\theta,L}(B_{T,L}-I)\) to
\(P_\theta(B_T-I)\), uniformly on compact complex \(\lambda\)-sets and
in \(\theta\). For the projection difference use strong convergence on
finite-rank approximants, with uniformity from the finitely many phase
coefficients. Determinant continuity gives the entire fixed-\(T\) limit.
This step only claims bounds at fixed \(T\). In the slow limit we use
\(m_T(R)=\operatorname{tr}RD_T\), i.e., the mean \(u_R\) of the finite-moment calculation. The mean results proved above give \(m_T(P_\theta)\to-1\) uniformly in the twist. The bulk return estimates there give \(A_T\to V\) strongly, \([V,P]=0\), and \([Q,UPU^*-P]\to0\) in \(\mathrm S_2\).

\subsection{Centering without determinants of non-trace-class
factors}\label{centering-without-determinants-of-non-trace-class-factors}

Work on the whole one-body space, extending compressed factors by
identity on the complement. For \(R=P\) or \(P_\theta\) and a projection
\(A\) equal to \(A_T\) or \(V\), put \[
 \begin{aligned}Y&=RAR,\quad X_R=RQR,\\
 S(R,A)&=I-R+R e^{i\lambda A}e^{-i\lambda Q}R,\\
 M(R,A)&=e^{-i\lambda Y}S(R,A)e^{i\lambda X_R}.\end{aligned}
\] At finite \(T\), \(S-I\in\mathrm S_1\) and \(\det S=d_T(R)\) by the
upper triangular block form of \(I+R(B_T-I)\). For instance the
off-diagonal shear can be removed by right or left triangular
factorization using the identity lower block, without inverting the
upper block.

For finite \(T\), \(Y-X_R=RD_TR\in\mathrm S_1\). Although the
individual exponentials need not have determinants, their product
\(H(\lambda)=e^{-i\lambda Y}e^{i\lambda X_R}\) differs from identity by
trace class, by Duhamel\textquotesingle s formula. Its logarithmic
derivative has trace \[
 \operatorname{tr}(H'H^{-1})=-i\operatorname{tr}
 \big[e^{-i\lambda Y}(Y-X_R)e^{i\lambda Y}\big]=-i m_T(R).
\] With \(H(0)=I\) this gives \(\det H=e^{-i\lambda m_T(R)}\). Write
\(M=(e^{-i\lambda Y}S e^{i\lambda Y})H\) and use similarity and
multiplicativity. Hence \[
 d_T(R)=e^{i\lambda m_T(R)}\det M(R,A_T).
\] No invertibility of \(S\) is assumed here.

Define \(g_\lambda(x)=(1+zx)e^{-i\lambda x}\). Multiplication in the
indicated order gives \[
 M(R,A)=g_\lambda(Y)g_{-\lambda}(X_R)
 +zz'e^{-i\lambda Y}RA(I-R)QR e^{i\lambda X_R}. \tag{1}
\] For both choices of \(A\), \([A,R],[Q,R]\in\mathrm S_2\), with
uniform bounds for large \(T\) and all twists. This verifies every ideal
in (1).

\begin{itemize}
\tightlist
\item
  The defects \(Y-Y^2=((I-R)AR)^*((I-R)AR)\) and
  \(X_R-X_R^2=((I-R)QR)^*((I-R)QR)\) are trace class.
\item
  The quotient \(h_\lambda(x)=(g_\lambda(x)-1)/(x(1-x))\) has removable
  endpoints and is bounded on \([0,1]\) uniformly on compact
  \(\lambda\)-sets. Thus \(g_\lambda(Y)-I=(Y-Y^2)h_\lambda(Y)\) is trace
  class and the same holds for the second factor. These differences are
  entire in trace norm by the removable quotient and functional
  calculus.
\item
  The cross term uses \(RA(I-R)\) and \((I-R)QR\) in \(\mathrm S_2\).
  Their product is in \(\mathrm S_1\). The exponential multipliers are
  bounded locally uniformly, with no trace ideal required.
\end{itemize}

Consequently \(M-I\) is entire in trace norm and locally bounded there
uniformly in \(T,\theta\), also for \(A=V\). In particular the formula
for \(M(R,V)\) is legitimate even though separating its uncentered
pieces into individual Fredholm determinants is unjustified.

\subsection{Untwisted factor and the moving
frame}\label{untwisted-factor-and-the-moving-frame}

Set \(X=PQP,\ F(\lambda)=\det g_\lambda(X)\), and
\(G_T=g_\lambda(PA_TP)\). All estimates below hold locally uniformly in
complex \(\lambda\). In (1) at \(R=P\), \(PA_T(I-P)\to0\) strongly
because \([V,P]=0\). Its Hilbert--Schmidt norm stays bounded.
Multiplication by the fixed Hilbert--Schmidt factor \((I-P)QP\) gives
convergence to zero in trace norm. Indeed approximate the latter in
Hilbert--Schmidt norm by a finite-rank operator, use strong convergence
on its finite-dimensional range, then bound the residual by the product
of the two Hilbert--Schmidt norms. Therefore \[
 M(P,A_T)=G_T g_{-\lambda}(X)+o_{\mathrm S_1}(1).
 \tag{2}
\]

Here is the necessary change of frame. Put \(W_T=R_T Q R_T\). Then \[
 U G_T U^*=g_\lambda(W_T),\qquad \|W_T-X\|\to0 .
\] For \(K_T=(I-R_T)QR_T=[Q,R_T]R_T\), the bulk return bounds above
imply \(K_T\to K=(I-P)QP\) in \(\mathrm S_2\), by adding and
subtracting \([Q,P]R_T\). Hence \[
 \|(W_T-W_T^2)-(X-X^2)\|_1
 \le(\|K_T\|_2+\|K\|_2)\|K_T-K\|_2\to0 .
\] The quotient \(h_\lambda(W_T)\to h_\lambda(X)\) in operator norm by
continuous functional calculus, uniformly on compact parameter sets by
compactness of the corresponding family of continuous functions. The
defect factorization gives \[
 \|UG_TU^*-g_\lambda(X)\|_1\to0,\qquad \det G_T\to F(\lambda).
\] In the original frame \(G_T\to I\) strongly, since \(PVP\) is a
projection. To see explicitly why trace-norm convergence there would be
wrong, \(X-X^2\) has trace \(\|QP(I-Q)\|_2^2>0\) by the two projection
splittings and the nonconstant initial symbol. Thus \(X\) has spectral
points in \((0,1)\). For real \(0<|\lambda|<2\pi\),
\(|g_\lambda(x)|^2=1-4x(1-x)\sin^2(\lambda/2)<1\) at such points. The
trace norm of \(G_T-I\) tends to \(\|g_\lambda(X)-I\|_1>0\), despite
strong convergence to identity. There is no simultaneous conjugation of
just one factor inside an operator product. First use (2), then factor
the determinant, then conjugate the separate determinant.

For clarity, determinant errors here and below are controlled by \[
 |\det(I+K)-\det(I+L)|\le
 \|K-L\|_1\exp(1+\|K\|_1+\|L\|_1).
\] All required bounds were obtained from (1). With the centering phase
this proves \[
 \boxed{\chi_{\rm ord}^\infty(\lambda)=e^{-i\lambda}F(\lambda)F(-\lambda)} .
\]

\subsection{A global formula for the physical
law}\label{a-global-formula-for-the-physical-law}

There is a direct way to isolate the same factor for every twist without
assuming any inverse exists. The essential comparison is \[
 M(P_\theta,A_T)-M(P,A_T)
 \ \longrightarrow\ M(P_\theta,V)-M(P,V)
 \quad\text{in }\mathrm S_1. \tag{3}
\] To verify it, use the definition of \(M\). All undifferenced factors
converge strongly together with their adjoints, with bounded norms
locally in \(\lambda\). The differences under the replacement
\(P\mapsto P_\theta\) converge in trace norm. Explicitly, \[
 P_\theta A_T P_\theta-PA_TP
 =\Delta_\theta A_T P_\theta+P A_T\Delta_\theta .
\] The same expansion works for the compressed \(B_T\) in \(S\), with
the additional term \(-\Delta_\theta\) from the complement. Here
\(B_T\to B_\infty=e^{i\lambda V}e^{-i\lambda Q}\) strongly with
adjoints, by the projection formulas. For differences of exponentials
use \[
 e^D-e^E=\int_0^1 e^{(1-r)D}(D-E)e^{rE}\,dr .
\] A trace-class factor on the left of a varying bounded factor requires
strong convergence of the latter\textquotesingle s adjoint, and one on
the right requires strong convergence of the latter itself. Both follow
here, also for complex \(\lambda\). These assertions follow first on
rank-one operators and then by trace-norm approximation. Telescoping the
three factors of \(M\) proves (3). The argument is uniform on compact
\(\lambda\)-sets and the phase circle, since \(\Delta_\theta\) has only
two fixed trace-class coefficients, the projection factors are finite
sums with continuous coefficients, and exponential series have uniformly
small tails on bounded sets. In the Duhamel integral the extra parameter
belongs to the compact interval \([0,1]\).

As \([V,P]=0\), (1) gives \(M(P,V)=g_{-\lambda}(X)\). Combining (2) and
(3) yields \[
 M(P_\theta,A_T)=G_T M(P_\theta,V)+o_{\mathrm S_1}(1).
 \tag{4}
\] Indeed the additional error is a product of \(I-G_T\) with
\(M(P_\theta,V)-M(P,V)\). It tends to zero in trace norm by strong
convergence of \(G_T\) to identity on a compact family of trace-class
operators. Compactness follows from trace-norm continuity in the
parameters just proved. Uniform strong convergence on fixed vectors
follows by polynomial approximation of the exponentials. Equation (4)
keeps the nonvanishing determinant of \(G_T\) while the local
disturbance has a trace-norm limit.

Taking determinants, using the twist mean limit proved above and
averaging, gives the global answer \[
 \boxed{\displaystyle
 \chi_{\rm TPM}^\infty(\lambda)=e^{-i\lambda}F(\lambda)\,
     \mathbb E_\theta\det M(P_\theta,V),\qquad \lambda\in\mathbb C .}
 \tag{5}
\] The convergence is locally uniform. No zero-free hypothesis is used.
Every determinant on the right is entire by the defect factorization and
locally uniformly bounded in phase, which permits the phase integral.
The formula describes the law implicitly by static operators \(P,Q,V\)
of this specific pump.

\subsection{Recovery of the integer
probabilities}\label{recovery-of-the-integer-probabilities}

The finite functions are \(2\pi\)-periodic in \(\lambda\), so both
successive locally uniform limits are periodic, even if individual
centered factors are not. Define \[
 p_\infty(j)=\frac1{2\pi}\int_{-\pi}^{\pi}
 e^{-ij\lambda}\chi_{\rm TPM}^\infty(\lambda)\,d\lambda ,
 \qquad j\in\mathbb Z ,
\] and similarly \(p_T\) after just the thermodynamic limit. These
coefficients are nonnegative by successive convergence from the actual
finite probabilities. To check mass and tails simultaneously, let \(f\)
be the difference of the generating functions at either limiting step.
Shift the coefficient contour to imaginary part \(-r\) for \(j>0\) and
\(+r\) for \(j<0\). The vertical sides cancel by periodicity. Thus for
\(r>\eta\ge0\) \[
 \sum_{j\in\mathbb Z}e^{\eta|j|}|\widehat f(j)|
 \le \left(1+\frac{2}{e^{r-\eta}-1}\right)
 \sup_{|\operatorname{Re}\lambda|\le\pi,\ |\operatorname{Im}\lambda|\le r}|f(\lambda)|.
\] The right side tends to zero in each step. In particular the laws
have unit mass and \[
 \lim_{T\to\infty}\lim_{L\to\infty}
 \sum_j e^{\eta|j|}|p_{L,T}(j)-p_\infty(j)|=0
 \quad\text{for every fixed }\eta\ge0 .
\] This proves total variation convergence and rules out probability
escaping to arbitrarily large transfers. Positivity comes from the
dephased finite law. No such premise is needed for the ordered
determinant.

\section{An explicit simultaneous linear size
path}\label{an-explicit-simultaneous-linear-size-path}

For fixed \(0<\delta_0<J\) and \(m_0>0\), set \[
 M=2J+m_0,\qquad n=\lceil 2eMT\rceil,\qquad
 \boxed{L(T)=3n+2},\qquad e=\exp(1).
\] There are \(L\) cells on each side of the cut. Thus the coefficient
of \(T\) in \(L(T)\) is \(6eM\). The finite physical law converges in
every fixed exponentially weighted \(\ell^1\) norm to the line law
above. Both generating functions converge locally uniformly on the
complex plane.

\subsection{Verify the finite objects}\label{verify-the-finite-objects}

The cells \(x=-L,\ldots,L-1\) are ordered \(A,B\). At \(s=t/T\), take
intracell hopping \(a=J+\delta_0\cos(2\pi s)\), hopping
\(b=J-\delta_0\cos(2\pi s)\) between \(B_x,A_{x+1}\), and potentials
\(d=-m_0\sin(2\pi s),-d\). All hoppings are real and positive with their
adjoints. The only omissions are the bonds beyond the open ends. The
initial state is the half-filled ground state of \(2L\) spinless
particles. Count particles on \(Q=1_{x\ge0}\), final minus initial, with
\(\hbar=1\).

The finite hopping block or its adjoint is upper bidiagonal with
diagonal \(a\) and superdiagonal \(b\). Its determinant is \(a^{2L}\).
The energy pairs are \(\pm\sqrt{d^2+\sigma_j^2}\) by singular value
decomposition. At time zero the least singular value is at least
\(a-b=2\delta_0\) by the reverse triangle inequality. At \(s=1/2\) the
vector \(((-a/b)^j)_{j=0}^{2L-1}\) leaves just the last row, giving
\(\sigma_{\min}\le a(a/b)^{2L-1}\). We keep the exact edge evolution.
Only the initial gap is used for a finite-volume spectral estimate.

On \(\ell^2(\mathbb Z;\mathbb C^2)\) extend the finite initial occupied
projection \(P_L\) by zero and the exact propagator \(U_L(t)\) by
identity. Write \(P,U(t)\) for their line counterparts. Put
\(A_L=U_L(T)^*QU_L(T)\), \(D_L=A_L-Q\), and use \(A,D\) for the line
expressions. The exterior identity gives exactly zero exterior
contribution to \(D_L\). There is no current at an artificial second
step.

For the many-body right-charge projectors \(\Pi_k\), initial Slater
density \(\rho_L\) and finite evolution \(\mathcal U_L\), the physical
pair probability is \[
 \operatorname{Tr}(\Pi_m\mathcal U_L\Pi_k\rho_L\Pi_k\mathcal U_L^*\Pi_m).
\] Summing against \(e^{i\lambda(m-k)}\) introduces the initial
dephasing \(\sum_k\Pi_k\rho_L\Pi_k\). By integer Fourier orthogonality
this equals the uniform phase average of the gauge-rotated Slater
states. Define \[
 G_\theta=e^{i\theta Q},\quad R_L=G_\theta P_LG_\theta^*,\quad R=G_\theta PG_\theta^*,
 \qquad z=e^{i\lambda}-1,\quad E=e^{-i\lambda Q}.
\] On occupied orbitals the ordered product is the compression of
\(e^{i\lambda A_L}E\). Subtracting \(e^{i\lambda Q}E=I\) gives \(zD_LE\)
exactly. The Slater overlap is therefore the determinant of \[
 S_L=I+zR_LD_LE R_L,\qquad S=I+zRDE R
\] for the finite and line problems respectively, with identity on the
unoccupied complement. The physical finite function is
\(\mathbb E_\theta\det S_L\) and the ordered one is \(\det S_L\) at
\(\theta=0\). The average is outside the determinant. We use no
spectral-law identification for the difference of the two charges.

\subsection{Audit the moving support and the cut in trace
norm}\label{audit-the-moving-support-and-the-cut-in-trace-norm}

Use the central projection \(\mathcal C=1_{[-n,n-1]}\) in cell
coordinates and \(b_*=J+\delta_0\). The row and column sums in absolute
value of either Hamiltonian are bounded by \(a+b+|d|\le M\). With
\(u=|B_{-1}\rangle,\ v=|A_0\rangle\), the instantaneous current is \[
 i[h,Q]=ib\big(|u\rangle\langle v|-|v\rangle\langle u|\big).
\] The exact cut difference is the integral from \(0\) to \(T\) of this
current conjugated by \(U(t)\) or \(U_L(t)\). In particular
\(\|D\|_1,\|D_L\|_1\le2b_*T\). Norm subscripts 1 and 2 denote trace and
Hilbert--Schmidt norms.

For \(w=u,v\), write \(w_t=U(t)^*w,\ w_{L,t}=U_L(t)^*w\). A product with
\(j\) Hamiltonians moves either starting cell by at most \(j\). At
\(j=n-1\) the extreme reachable cells from the pair are \(-n\) and
\(n-1\). Every intermediate step also stays inside this interval for
\(j<n\). Hence the two adjoint Dyson polynomials through degree \(n-1\)
coincide and are supported in \(\mathcal C\). Each tail has norm bounded
uniformly for \(t\le T\) by \[
 \sum_{j=n}^\infty (Mt)^j/j!\le e^{-n}\exp(eMt)
 \le\epsilon:=\exp(eMT-n)\le e^{-n/2}.
\] The last inequality uses the ceiling in the stated direction. Thus
\(\|w_{L,t}-w_t\|\le2\epsilon\), and
\(\|(I-\mathcal C)w_t\|\le\epsilon\). Each dyad of unit vectors changes
by at most \(4\epsilon\) in trace norm by telescoping its two slots.
Projecting a line dyad on one exterior side costs at most \(\epsilon\).
There are two dyads. \[
 \|D_L-D\|_1\le8b_*T\epsilon,\qquad
 \max\{\|(I-\mathcal C)D\|_1,\|D(I-\mathcal C)\|_1\}\le2b_*T\epsilon .
 \tag{1}
\]

\subsection{Initial projector and an independent two-sided compression
calculation}\label{initial-projector-and-an-independent-two-sided-compression-calculation}

Put \[
 q=1-(2\delta_0/M)^2,\qquad \alpha_n=q^{n+1}/(1-q).
\] Here \(0<q<1\). For either initial Hamiltonian \(h_0\), on its own
space, the negative spectral projector is approximated by \[
 p_n(h_0)=\frac12\left[I-\frac{h_0}{M}
 \sum_{j=0}^n\frac{\binom{2j}{j}}{4^j}(I-h_0^2/M^2)^j\right].
\] The spectral gap gives \(\|I-h_0^2/M^2\|\le q\), and the coefficients
are at most one. The error is at most \(\alpha_n/2\) in operator norm.
The polynomial is evaluated before the finite result is extended by
zero. Otherwise the exterior zero-energy sector would invalidate the gap
estimate.

Starting in \([-n,n-1]\), all paths of degree at most \(2n+1\) remain in
\([-3n-1,3n]\), contained in \([-3n-2,3n+1]\). Therefore the polynomial
actions coincide on the entire central subspace, even when the output is
measured on the whole line. This yields an operator estimate without any
growing count of columns. \[
 \|(R_L-R)\mathcal C\|=\|\mathcal C(R_L-R)\|\le\alpha_n .
\] Indeed \(\mathcal C\) commutes with the twists. Globally
\(-I\le R_L-R\le I\).

Now fix a compact \(K\subset\mathbb C\). Let
\(r=\sup_K|\operatorname{Im}\lambda|\), \(Z=\sup_K|z|\), and
\(Z'=\sup_K|e^{-i\lambda}-1|\). Compare the projected current vectors
directly. For \(F=I\) or \(E^*\), \([F,\mathcal C]=0\), and \[
 \|R_L F w_{L,t}-R F w_t\|
 \le \|F\|\,(2\epsilon+\alpha_n+\epsilon).
\] The three terms are respectively the dynamical difference, the
central projector error, and the exterior tail. In particular
\(\|E^*\|\le e^r\), including at nonreal \(\lambda\).

The line dyad sandwiched in \(RDE R\) is
\(|R u_t\rangle\langle R E^* v_t|\), with the other dyad obtained by
exchanging \(u,v\). The adjoint on \(E\) is essential. The left vectors
have norm at most one, and the right ones at most \(e^r\), for both
samples. Thus each dyad difference costs at most
\(2e^r(3\epsilon+\alpha_n)\) in trace norm. Integrating both with their
coefficients proves the asserted compression bound. \[
 \sup_{\theta\in[0,2\pi],\,\lambda\in K}\|S_L-S\|_1
 \le Z e^r b_*T(12\epsilon+4\alpha_n).
 \tag{2}
\] This calculation does not divide by \(z\), assume global norm
convergence of the projectors, or estimate the two occupied sides by a
single central compression.

\subsection{Common centering and the determinant
prefactor}\label{common-centering-and-the-determinant-prefactor}

\subsubsection{Line bounds entering the
comparison}\label{line-bounds-entering-the-comparison}

The established infinite-line inputs needed here are
\(\operatorname{tr}PD\to-1\) and \(\|[Q,U(T)PU(T)^*-P]\|_2\to0\). Let
\(C=QP(I-Q)\). The same initial polynomial argument gives exponential
decay of \(P_{xy}\) by choosing the polynomial degree below the cell
separation. Summing the cross-cut entries absolutely gives
\(C\in\mathrm S_1\), since displacement \(j>0\) has \(j\) crossing
pairs. Then \[
 R-P=(e^{i\theta}-1)C+(e^{-i\theta}-1)C^* .
\] For example, the following constants suffice for all sufficiently
large \(T\). \[
 m_*=2+4\|C\|_1,\qquad H=1+\|[Q,P]\|_2+8\|C\|_2 .
\] Indeed \(m=\operatorname{tr}RD=\operatorname{tr}RDR\) is real and
\(|m|\le m_*\) by \(\|D\|\le1\). Also
\([A,P]=U(T)^*[Q,U(T)PU(T)^*]U(T)\). Replacing \(P\) in the commutator
with \(R\) adds at most \(2\|R-P\|_2\). The \(Q\) commutator is
unitarily conjugated by the twist. These estimates give \[
 \|(I-R)AR\|_2,\ \|(I-R)QR\|_2\le H .
\] No estimate of a finite-volume adiabatic error in its minimum gap has
entered.

\subsubsection{Legitimacy of the common scalar
phase}\label{legitimacy-of-the-common-scalar-phase}

Set \(X=RQR,\ Y=RAR\) on the line. For either \(S_j=S_L,S\) use
\(N_j=e^{-i\lambda Y}S_j e^{i\lambda X}\), denoted \(N_L,N\)
respectively. Even though \(S_L\) uses a different occupied subspace,
these are all operators on the same Hilbert space. Since \(Y-X=RDR\) is
trace class, \(W=e^{-i\lambda Y}e^{i\lambda X}\) differs from identity
by trace class, as follows by integrating its derivative. It is
invertible, and \[
 W' W^{-1}=-i e^{-i\lambda Y}(Y-X)e^{i\lambda Y}.
\] The trace of this expression is \(-im\). Thus
\(\det W=e^{-i\lambda m}\) by the determinant derivative identity and
\(W(0)=I\). The factorization \[
 N_j=(e^{-i\lambda Y}S_j e^{i\lambda Y})W
\] uses a bounded similarity and a product of identity plus trace-class
factors. It gives \(\det S_j=e^{i\lambda m}\det N_j\) for both choices.
It needs neither an inverse of \(S_j\) nor determinants of the
individual exponentials. In particular no finite mean has been
substituted for the line mean.

\subsubsection{Uniform trace bound and a direct scalar
test}\label{uniform-trace-bound-and-a-direct-scalar-test}

Write \(z'=e^{-i\lambda}-1\), \(g_\lambda(x)=(1+zx)e^{-i\lambda x}\),
and \[
 h_K=\max_{\lambda\in K,\ \sigma=\pm1,\ x\in[0,1]}
 \left|\frac{g_{\sigma\lambda}(x)-1}{x(1-x)}\right|
\] using removable endpoint values. Multiplying the two projection
exponentials inside the line compression gives \[
 N=g_\lambda(Y)g_{-\lambda}(X)+
 zz'e^{-i\lambda Y}RA(I-R)QR e^{i\lambda X}.
\] Both \(Y-Y^2\) and \(X-X^2\) are squares of the form \(B^*B\) for the
off-diagonal blocks bounded above in Hilbert--Schmidt norm. Their trace
norms are at most \(H^2\). The two centered factors minus identity each
cost at most \(h_KH^2\) in trace norm by the scalar quotient, and the
product of those differences costs at most \(h_K^2H^4\). The cross term
has two Hilbert--Schmidt factors and two bounded exponentials.
Accordingly \[
 \|N-I\|_1\le B_K:=2h_KH^2+h_K^2H^4+ZZ'e^{2r}H^2.
\] Since \(X,Y\) are positive contractions, the common exponentials in
\(N_L-N\) cost at most \(e^{2r}\) together. By (2), \[
 \|N_L-N\|_1\le\delta_K(T):=Ze^{3r}b_*T(12\epsilon+4\alpha_n).
\] All these inequalities are uniform in the real dephasing phase.

For an independent check at possible determinant zeros, let
\(d_1=\|N_L-N\|_1>0\) and \(B=(N_L-N)/d_1\). The entire scalar function
\(f(w)=\det(N+wB)\) obeys \(|f(w)|\le\exp(B_K+|w|)\) by the Fredholm
determinant bound. Cauchy\textquotesingle s derivative estimate on the
unit circle about \(t\in[0,d_1]\) gives \(|f'(t)|\le\exp(B_K+d_1+1)\).
Integrate along the segment and restore the common scalar phase. The
case \(d_1=0\) is immediate. We obtain \[
 \boxed{\displaystyle
 \sup_{\theta\in[0,2\pi],\,\lambda\in K}|\det S_L-\det S|
 \le \delta_K(T)\exp\!\big(rm_*+1+B_K+\delta_K(T)\big).}
 \tag{3}
\] This gives the uniform compact-field comparison. Also
\(|\det S_L|\le\exp(rm_*+B_K+\delta_K(T))\). Neither estimate requires a
zero-free domain.

With \(c=\min(1/2,-\log q)>0\), \(\epsilon\le e^{-cn}\) and
\(\alpha_n\le q e^{-cn}/(1-q)\). Hence the comparison is
\(O_K(Te^{-cn})\). The rate is for finite versus line evolution at equal
time. The path is fixed before \(K\) is chosen. Constants may depend on
\(K\) and the fixed physical parameters.

\subsection{Full law and final scope}\label{full-law-and-final-scope}

Taking the phase average of (3) gives the physical comparison. Setting
\(\theta=0\) gives the ordered comparison. In each case add the locally
uniform line-to-limit error from the preceding section. This proves
convergence along \(L=3\lceil2eMT\rceil+2\) to the following entire
functions.

With Fourier transform \(\sum_x e^{-ikx}\psi_x\), define the initial
Bloch matrix \(h_0(k)=(a(0)+b(0)\cos k)\sigma_x+b(0)\sin k\,\sigma_y\),
\(H_0=h_0/|{\bf h}_0|\), \(P=(I-H_0)/2\), and
\(V=(I-\operatorname{sgn}(\sin k)H_0)/2\). Put \[
 F(\lambda)=\det g_\lambda(PQP),\qquad
 \mathcal M_\lambda(R,V)=e^{-i\lambda RVR}
 \big(I-R+R e^{i\lambda V}e^{-i\lambda Q}R\big)e^{i\lambda RQR}.
\] The two limits are \[
 \begin{aligned}
 \chi^\infty_{\rm TPM}(\lambda)&=e^{-i\lambda}F(\lambda)
     \mathbb E_\theta\det\mathcal M_\lambda(G_\theta P G_\theta^*,V),\\
 \chi^\infty_{\rm ord}(\lambda)&=e^{-i\lambda}F(\lambda)F(-\lambda).
 \end{aligned}
\] Here the entire centered product has a Fredholm determinant by the
defect estimate with \(A=V\), since \([V,P]=0\) and the twist changes
\(P\) by a trace-class operator. The separate factor \(F(\lambda)\) from
the final cut is retained.

Let \(p_\infty\) be the Fourier coefficients of the limiting TPM
function. For each fixed \(\eta\ge0\) choose \(r_0>\eta\). On the
rectangle
\(K_0=\{|\operatorname{Re}\lambda|\le\pi,\ |\operatorname{Im}\lambda|\le r_0\}\)
the TPM difference \(f_T=\chi^{\rm TPM}_{L(T),T}-\chi^\infty_{\rm TPM}\)
tends uniformly to zero. It is entire and \(2\pi\)-periodic. In the
coefficient integral against \(e^{-ij\lambda}\) shift down by \(ir_0\)
for positive \(j\), up by \(ir_0\) for negative \(j\). The vertical
sides cancel. This gives \[
 \sum_{j\in\mathbb Z} e^{\eta|j|}|p_{L(T),T}(j)-p_\infty(j)|
 \le\left(1+\frac{2}{e^{r_0-\eta}-1}\right)\sup_{K_0}|f_T|
 \longrightarrow0 .
\] Thus the probability law retains positivity and unit mass. The
ordered function needs no probability interpretation. The estimate does
not assign an exponential rate to the bulk slow limit.

\section{Scope}
The comparison concerns a single cycle of the stated loop, a fixed middle cut, a half-filled initial Slater ground state, and the indicated iterated limit. The excess is positive at each admissible parameter point, but need not have a uniform positive lower bound up to degeneracy of the initial hopping. The full-law statement concerns the sequential limit and the explicit simultaneous linear path established above. It makes no claim about repeated-cycle diffusion or the opposite order of limits in the projective protocol.

\section*{AI usage declaration}
The author formulated the research questions and directed the research.
The AI assistant carried out the research and drafted most of the manuscript
under the author's direction. The author personally checked and understood
some, but not all, parts of the work.

\section*{Data and reproducibility}
No external data or numerical fitting are used. The derivation is analytical and
uses the stated finite-chain model, operator-ideal estimates and limiting procedures.


\begin{thebibliography}{9}
\bibitem{Thouless} D. J. Thouless, Quantization of particle transport, \emph{Phys. Rev. B} \textbf{27}, 6083--6087 (1983). \href{https://doi.org/10.1103/PhysRevB.27.6083}{doi:10.1103/PhysRevB.27.6083}.
\bibitem{SR} A. Shelankov and J. Rammer, Charge transfer counting statistics revisited, \emph{Europhys. Lett.} \textbf{63}, 485--491 (2003). \href{https://doi.org/10.1209/epl/i2003-00567-2}{doi:10.1209/epl/i2003-00567-2}.
\bibitem{AEGS} J. E. Avron, A. Elgart, G. M. Graf, L. Sadun, Optimal quantum pumps, \emph{Phys. Rev. Lett.} \textbf{87}, 236601 (2001). \href{https://doi.org/10.1103/PhysRevLett.87.236601}{doi:10.1103/PhysRevLett.87.236601}.
\bibitem{Tao263} L. Tao, A nondegenerate two-projective charge law with integer limiting mean in an open dimer pump, Zenodo (2026). \href{https://doi.org/10.5281/zenodo.25487155}{doi:10.5281/zenodo.25487155}.
\end{thebibliography}
\end{document}